\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Free fall around a slowly rotating star: the meridional drift at second order measures the departure from Kerr, and the frame-dragging weight is the inverse focusing of radial light},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Free fall around a slowly rotating star: the meridional drift at
second order measures the departure from Kerr, and the frame-dragging
weight is the inverse focusing of radial light}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
Take dust falling freely from rest at infinity with zero angular
momentum around a rotating body. We ask when its congruence acquires a
meridional component, \(u_\theta \ne 0\), at second order in the angular
momentum \(J\).

\begin{itemize}
\tightlist
\item
  \textbf{Kerr.} It never does, at any order: with energy \(E = 1\) and
  \(L = 0\) the Hamilton--Jacobi equation separates with a
  \(\theta\)-free radial part, and Carter's constant is zero. The
  proper-time slice is known exactly: a sum of three squares, smooth
  through the horizon, with the volume element of flat oblate spheroidal
  coordinates and scalar curvature
  \(R = -4Ma^2r\,P_2(\cos\theta)/(r^2 + a^2\cos^2\theta)^3\) at every
  spin. It is not conformally flat, so it carries genuine tensor
  content, with no drift.
\item
  \textbf{The truncated metric.} The usual slow-rotation metric,
  Schwarzschild plus the frame-dragging term
  \(-4J\sin^2\theta\,dt\,d\phi/r\), does produce an \(O(J^2)\) drift.
  That drift is spurious: that metric is not Kerr's at \(O(J^2)\), and
  restoring Kerr's diagonal \(O(a^2)\) terms cancels it.
\item
  \textbf{A slowly rotating star.} Its exterior to \(O(J^2)\) is Hartle
  and Thorne's: Kerr's, plus a static quadrupole perturbation of
  amplitude \(c = -\tfrac54(Q - Q_{\rm Kerr})/M^3\), where \(Q\) is the
  mass quadrupole and \(Q_{\rm Kerr} = -J^2/M\). The drift is
  \(u_\theta = \tfrac32c\,w(r)\sin2\theta\), with
  \(w' = -A(2 - f)/2f\sqrt{1 - f}\) and \(A = Q_2^2(r/M - 1)\). It
  vanishes identically exactly when the exterior is Kerr's. Far out it
  is the Newtonian quadrupole's tangential pull on infalling dust, times
  \((1 + 2M/r)/(1 - 2M/r)\).
\end{itemize}

So free fall around a star measures the star's no-hair deficit. Inside
the star, Hartle's frame-dragging equation has weight
\(j = e^{-(\nu + \lambda)/2}\), and we show \(j = 1/F\), where \(F\) is
the focusing of radial light by \(\rho + p\) that slows static clocks.
The momentum \((\rho + p)(\Omega - \omega)\) that drags frames is
weighted by the same factor that slows the clocks.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322819}{10.5281/zenodo.24322819},
with its verification scripts (tests 604, 619, 620, 621 and 3016) and
run log. Appendix V indexes every displayed result against the check
that verifies it and discloses the use of AI systems. The author's other
work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} Slowly rotating stars are described to first
order in \(J\) by Hartle's frame-dragging equation (Hartle 1967), and to
second order by the Hartle--Thorne metric, whose exterior has mass,
angular momentum and quadrupole \(Q\) (Hartle and Thorne 1968). For
Kerr, \(Q = -J^2/M\). For neutron stars \(Q\) is several times larger,
by a factor that depends on the equation of state (Laarakkers and
Poisson 1999; Pappas and Apostolatos 2012). Kerr's geodesics separate
(Carter 1968). Kerr has Painlevé--Gullstrand-type forms built on
observers falling from infinity (Doran 2000; Natário 2009). The metric
with only the first-order frame-dragging term is a solution to \(O(J)\)
only.

\textbf{What is new.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In Kerr the zero-angular-momentum free-fall congruence from rest has
  no meridional component at any order. The truncated metric's
  \(O(J^2)\) drift is an artefact (Section 3, Proposition 3.2).
\item
  The Kerr proper-time slice in closed form at every spin: its metric,
  its scalar curvature \(-4Ma^2rP_2/\Sigma^3\) by three routes, and its
  Cotton tensor, which is nonzero (Section 3, Proposition 3.3 to
  Corollary 3.6).
\item
  Around a slowly rotating star the \(O(J^2)\) drift is proportional to
  \(Q - Q_{\rm Kerr}\) and to nothing else (Theorem 4.1). Free fall
  measures the departure from Kerr.
\item
  Hartle's weight is the inverse focusing factor, \(j = 1/F\)
  (Proposition 5.1).
\end{enumerate}

The dust free-fall slicing outside a star is the physical foliation of a
hypersurface advancing through flat four-space {[}W4{]}; every result
below is a statement in general relativity.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-congruence}{%
\subsection{2. The congruence}\label{the-congruence}}

Units are \(G = c = 1\) in §§2--4, and \(G\) is restored in §5; the
\(c\) of §4 is the dimensionless quadrupole amplitude. Dust falling from
rest at infinity with zero angular momentum has \(u_a = -\partial_aS\)
with
\[S = t + W(r, \theta), \qquad g^{ab}\partial_aS\,\partial_bS = -1, \tag{2.1}\]
energy \(E = -u_t = 1\) and \(L = 0\); it is future-directed,
\(u^t > 0\). The congruence is irrotational by construction. Its
meridional component is \(u_\theta = -\partial_\theta W\). At \(J = 0\),
\(W = W_0(r)\) with \(W_0' = \sqrt{1 - f}/f\), \(f = 1 - 2M/r\), the
ingoing branch (\(u^r < 0\)): Painlevé--Gullstrand free fall.
\emph{(test 619 P4)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{kerr-and-the-truncated-metric}{%
\subsection{3. Kerr, and the truncated
metric}\label{kerr-and-the-truncated-metric}}

\textbf{Proposition 3.1 (Kerr: no drift at any order).} \emph{In
Boyer--Lindquist coordinates, with \(\rho^2 = r^2 + a^2\cos^2\theta\)
and \(\Delta = r^2 - 2Mr + a^2\), for any \(W(r, \theta)\),}
\[\rho^2\big(g^{ab}\partial_aS\,\partial_bS + 1\big) = \Delta W_r^2 + W_\theta^2 - \Big[\frac{(r^2 + a^2)^2}\Delta - r^2 - a^2\Big].\]
\emph{The bracket does not depend on \(\theta\), so \(W = W(r)\) solves
(2.1) exactly, and \(u_\theta = 0\) at every order in \(a\). This is
Carter's constant set to zero, the value regular on the axis.}
\emph{(test 604 P1, P2)}

\textbf{Proposition 3.2 (the truncated metric's drift is spurious).}
\emph{For
\(ds^2 = -f\,dt^2 + dr^2/f + r^2d\Omega^2 - (4J/r)\sin^2\theta\,dt\,d\phi\),
the \(J^2\) coefficient of \(g^{tt}\) is \(+4\sin^2\theta/f^2r^4\). So
(2.1) needs \(W = W_0 + J^2W_2\) with \(W_2 = -2\sin^2\theta\,I(r)\),
\(I' = 1/f^2r^4\sqrt{1 - f}\). This metric differs from Kerr's at
\(O(a^2)\) in \(g_{tt}\), \(g_{rr}\), \(g_{\theta\theta}\) and
\(g_{\phi\phi}\), and with those terms restored the \(\theta\)-dependent
source cancels.} \emph{(test 604 P3--P5)}

So any second-order effect computed in the first-order frame-dragging
metric must be checked against Kerr's, or for a star against Hartle and
Thorne's.

\textbf{The slice itself.} Write \(\Sigma = r^2 + a^2\cos^2\theta\) and
\(\alpha = \sqrt{2Mr(r^2 + a^2)}\), so \(W' = \alpha/\Delta\). These
slices are the time slices of Doran's form of Kerr (Doran 2000).

\textbf{Proposition 3.3 (the slice metric).} \emph{With the radial twist
\(d\tilde\phi = d\phi + a\alpha\,dr/\Delta(r^2 + a^2)\), the induced
metric on \(S = \mathrm{const}\) is}
\[h = \frac{\Sigma}{r^2 + a^2}\Big(dr - \frac{a\sin^2\theta\,\alpha}{\Sigma}\,d\tilde\phi\Big)^2 + \Sigma\,d\theta^2 + (r^2 + a^2)\sin^2\theta\,d\tilde\phi^2 .\]
\emph{No factor of \(\Delta\) survives, so the slice is smooth through
the ergosphere and the horizon. Its volume element is
\(\Sigma\sin\theta\), independent of \(M\): that of flat space in oblate
spheroidal coordinates. At \(M = 0\) it is flat space in those
coordinates.} \emph{(test 621 P2)}

\textbf{Theorem 3.4 (the exact curvature).} \emph{At every spin and
every \(r > 0\),} \[R(h) = -\frac{4Ma^2r\,P_2(\cos\theta)}{\Sigma^3} .\]
\emph{The same function comes from the slice's own Christoffel symbols,
from the untwisted Boyer--Lindquist induced metric, and from the vacuum
Hamiltonian constraint \(R = K_{ij}K^{ij} - K^2\) with
\(K_{\mu\nu} = \nabla_\mu u_\nu\) computed from the Kerr metric and
pulled back to the slice. The expansion is \(K = -\alpha'/\Sigma\): the
infalling congruence converges.} \emph{(test 621 P3, P4)}

\textbf{Theorem 3.5 (the slice is not conformally flat).} \emph{The
Cotton tensor of \(h\) is nonzero (at
\((r, \cos\theta, a, M) = (2, \tfrac12, 1, 5)\), where \(\alpha = 10\),
its components are nonzero rationals), and it vanishes identically at
\(M = 0\). So the slice around a spinning hole carries tensor content
that is neither conformal nor gauge, and it carries it with
\(u_\theta \equiv 0\).} \emph{(test 621 P6)}

\textbf{Corollary 3.6 (order by order).}

\begin{itemize}
\tightlist
\item
  \(O(a^0)\): the flat Painlevé--Gullstrand slice.
\item
  \(O(a)\): \(h_{r\tilde\phi} = -a\sin^2\theta\sqrt{2M/r}\), removed by
  \(\tilde\phi = \hat\phi - \tfrac23a\sqrt{2M}\,r^{-3/2}\), whose
  orthonormal generator falls as \(r^{-1/2}\). Frame dragging at this
  order changes the chart, not the geometry.
\item
  \(O(a^2)\): \(R = -4Ma^2P_2(\cos\theta)/r^5\), pure \(\ell = 2\), with
  zero average over every sphere.
\item
  \(O(a^4)\): \(R \ni +6Ma^4\cos^2\theta\,(3\cos^2\theta - 1)/r^7\).
\end{itemize}

\emph{(test 621 P5)}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{a-slowly-rotating-star}{%
\subsection{4. A slowly rotating star}\label{a-slowly-rotating-star}}

To \(O(J^2)\), the exterior of a slowly rotating star is Kerr's, to
\(O(a^2)\) with \(a = J/M\), plus a static quadrupole perturbation of
Schwarzschild with amplitude \(c = -\tfrac54(Q - Q_{\rm Kerr})/M^3\),
\(Q\) the mass quadrupole (Hartle and Thorne 1968, whose quadrupole
function \(k_1\) enters \(g_{tt}\) as \(2k_1P_2\) and carries
\(\tfrac58(Q_{\rm HT} - J^2/M)/M^3\), with \(Q_{\rm HT} = -Q\); we use
the form of Abramowicz et al.~2003). With \(x = r/M - 1\) and
\(P_2 = P_2(\cos\theta)\), the perturbation is
\[g_{tt} = -f(1 + cA\,P_2), \quad g_{rr} = f^{-1}(1 - cA\,P_2), \quad g_{\theta\theta} = r^2(1 + cK\,P_2), \quad g_{\phi\phi} = \sin^2\theta\,g_{\theta\theta},\]
\[A = Q_2^2(x), \qquad K = \frac{2M}{\sqrt{r(r - 2M)}}Q_2^1(x) - Q_2^2(x),\]
with \(Q_2^m\) the associated Legendre functions of the second kind in
the real form used by Hartle and Thorne on \(x > 1\),
\[Q_2^1(x) = \sqrt{x^2 - 1}\left[\frac{3x^2 - 2}{x^2 - 1} - \frac32x\ln\frac{x + 1}{x - 1}\right], \qquad
Q_2^2(x) = \frac32(x^2 - 1)\ln\frac{x + 1}{x - 1} - \frac{3x^3 - 5x}{x^2 - 1}\]
(tables and computer algebra differ from these by signs or phases on
\((1, \infty)\)). It solves the linearised vacuum equations exactly
\emph{(test 619 P1)}. At large \(r\), \(A \to 8M^3/5r^3\), so the
\(g_{tt}\) perturbation tends to \(+2(Q - Q_{\rm Kerr})P_2/r^3\): the
Newtonian potential \(-(Q - Q_{\rm Kerr})P_2/r^3\) of the excess mass
quadrupole \emph{(test 619 P5)}.

\textbf{Theorem 4.1.} \emph{To \(O(J^2)\) the free-fall congruence (2.1)
around the star is \(S = t + W_0^{\rm Kerr}(r) + cw(r)P_2(\cos\theta)\),
with}
\[w'(r) = -\frac{A(r)\,(2 - f)}{2f\sqrt{1 - f}}, \qquad w(r) \to 0 \text{ as } r \to \infty, \quad\text{so}\quad
w(r) = \int_r^\infty\frac{A(r')\,(2 - f(r'))}{2f(r')\sqrt{1 - f(r')}}\,dr' > 0,\]
\emph{the dust having no meridional velocity at infinity, and its
meridional component is}
\[u_\theta = \tfrac32\,c\,w(r)\sin2\theta \;\propto\; Q - Q_{\rm Kerr}.\]
\emph{It vanishes identically if and only if \(Q = -J^2/M\), that is, if
and only if the exterior is Kerr's to \(O(J^2)\). The angular term \(K\)
does not enter at this order.} \emph{(test 619 P2; Kerr's part from
Proposition 3.1)}

\textbf{Corollary 4.2 (the Newtonian limit).} \emph{At large \(r\),
\(w'\) tends to the Newtonian Hamilton--Jacobi value \(-A/2\sqrt{2M/r}\)
for dust falling in the quadrupole potential, with the exact ratio
\((1 + 2M/r)/(1 - 2M/r)\).} \emph{(test 619 P3)}

So the drift is the quadrupole's tangential pull on infalling dust, and
the part of it that Kerr's own quadrupole would produce is absent. Only
the excess over Kerr acts. For a neutron star, \(Q\) is several times
\(Q_{\rm Kerr}\), so the drift is real and of order \(J^2\).

\textbf{The slice stays radially flat.} Solving the eikonal equation
(2.1) directly as an exact first-order jet in \(c\) returns Theorem
4.1's \(w'\) and gives the induced radial metric component
\(h_{rr} = g_{rr} + g_{tt}(\partial_r S)^2 = 1 + 0\cdot c\). Whenever
\(g_{tt}g_{rr} = -1\), the radial eikonal yields
\((\partial_r S)^2 = (1 - N^2)/N^4\) with \(N^2 = -g_{tt}\), forcing
\(h_{rr} = 1\) identically: the Painlevé--Gullstrand flat radial
direction survives the Hartle--Thorne quadrupole at \(O(c)\) (breaking
\(g_{tt}g_{rr} = -1\) via \(g_{rr} = f^{-1}(1 - \tfrac32 cAP_2)\) leaves
\(h_{rr}^{(1)} = -\tfrac12 AP_2\)). Thus the excess quadrupole enters
the slice through its angular components and the drift, leaving the
radial line element Euclidean. In \(u = M/(r - M)\),
\(A = Q_2^2 = \tfrac85 u^3 + \tfrac{64}{35}u^5 + O(u^7)\) and
\(K = -\tfrac85 u^3 + \tfrac45 u^4 + O(u^5)\). \emph{(test 3016 P5--P6,
C1)}

\textbf{Proposition 4.2a (the far slice reads the full mass
quadrupole).} \emph{At \(O(1/r^5)\) the free-fall slice's negative
Einstein endomorphism \(\mathbb M = -G\) equals the full mass quadrupole
\(Q\) times one closed form \(\mathbb M_{\rm closed}(r, x)\),
\(x = \cos\theta\), identical for every slowly rotating body: the
Hartle--Thorne proper-time slice for any \(Q\) and Kerr's Doran slice
with \(Q = Q_{\rm Kerr}\) agree in all nine components. Its invariants
are \(R = 4QP_2(x)/r^5\) (extending Corollary 3.6's \(O(a^2)\) curvature
\(-4Ma^2P_2/r^5\) to arbitrary \(Q\)) and}
\[\det\mathbb M_{\rm closed} = \frac{(1 + x^2)(9 + 7x^2 - 4x^4)}{r^{15}},\]
\emph{whose numerator is at least \(9\) on \([-1, 1]\).} \emph{(test
3016 P7, C2)}

So far from any rotating body the slice's curvature reads the whole mass
quadrupole \(Q\), whatever carries it, while the meridional drift of
Theorem 4.1 isolates the excess \(Q - Q_{\rm Kerr}\) that tells a star
from a black hole.

\emph{Remark 4.3 (one chart).} Boyer--Lindquist and Hartle--Thorne
coordinates differ by \(\theta\)-dependent shifts at \(O(a^2)\). That
change of coordinates is built from \(M\) and \(a\) alone, and acting on
the quadrupole term, which is already \(O(J^2)\), it contributes only at
\(O(J^4)\). So to \(O(J^2)\) the whole exterior is written in one chart,
Kerr's part in Boyer--Lindquist form and the quadrupole in
Regge--Wheeler gauge, and Theorem 4.1 is a statement in that chart.
Corollary 4.2 shows the quadrupole part is physical: it is the Newtonian
pull of the excess quadrupole.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{inside-the-star-the-frame-dragging-weight-is-the-inverse-focusing}{%
\subsection{5. Inside the star: the frame-dragging weight is the inverse
focusing}\label{inside-the-star-the-frame-dragging-weight-is-the-inverse-focusing}}

For a static star,
\(ds^2 = -e^\nu dt^2 + e^\lambda dr^2 + r^2d\Omega^2\), the lapse
factorises as \(N = N_{\rm tilt}F\), with
\(N_{\rm tilt} = \sqrt{1 - 2Gm/r} = e^{-\lambda/2}\) the tilt of the
Flamm embedding and \(F = \exp(-4\pi G\int_r^Rr'g_{rr}(\rho + p)\,dr')\)
the focusing of radial light {[}R2{]}. Hartle's equation for
\(\bar\omega = \Omega - \omega\) is
\[\frac1{r^4}\frac d{dr}\Big(r^4j\frac{d\bar\omega}{dr}\Big) + \frac4r\frac{dj}{dr}\,\bar\omega = 0, \qquad j = e^{-(\nu + \lambda)/2}.\]

\textbf{Proposition 5.1.} \emph{\(j = 1/(N\sqrt{g_{rr}}) = 1/F\).
Equivalently, from
\(G^r{}_r - G^t{}_t = e^{-\lambda}(\nu' + \lambda')/r = 8\pi G(\rho + p)\),}
\[(\ln j)' = -4\pi G\,r\,g_{rr}(\rho + p) = -(\ln F)',\] \emph{with
\(j = F = 1\) at the surface. So the second term of Hartle's equation is
\(-16\pi G\,g_{rr}(\rho + p)\,j\,\bar\omega\): the momentum
\((\rho + p)(\Omega - \omega)\) that drags frames, weighted by the
inverse focusing. Outside the star \(j = 1\) and \(\omega = 2GJ/r^3\).}
\emph{(test 620 P1, P2, P4; and numerically for the uniform star, P3)}

So the \(\rho + p\) that slows static clocks below the tilt is the same
\(\rho + p\) that carries the momentum dragging the frames, and the same
factor \(F\) appears in both, once as a product and once as a
reciprocal.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{6. Summary}\label{summary}}

Zero-angular-momentum dust falling from rest has no meridional drift in
Kerr at any order, and its proper-time slice is known exactly: smooth
through the horizon, with scalar curvature
\(-4Ma^2rP_2(\cos\theta)/\Sigma^3\) and a nonzero Cotton tensor, so it
carries genuine tensor content with no drift. The drift that appears at
\(O(J^2)\) in the first-order frame-dragging metric is an artefact of
truncation. Around a real slowly rotating star the drift at \(O(J^2)\)
is proportional to \(Q - Q_{\rm Kerr}\). It is the tangential pull of
the star's excess quadrupole, and it vanishes exactly for a Kerr
exterior: free fall measures the no-hair deficit. Inside the star,
Hartle's frame-dragging weight is the inverse of the focusing factor
that slows the clocks.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.}\\
\texttt{test\_604\_kerr\_free\_fall\_no\_drift.py} (6
checks), \texttt{test\_619\_hartle\_thorne\_drift.py} (5),
\texttt{test\_620\_hartle\_j\_is\_inverse\_focusing.py} (4),
\texttt{test\_621\_exact\_kerr\_leaf.py} (16) and
\texttt{test\_3016\_ext5\_kerr\_BL\_and\_HT.py} (10), all pass (41
checks total). Each docstring registers its checks before the run. The
run log is \texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 3.1 & 604 P1, P2 \\
Proposition 3.2 & 604 P3, P4, P5 \\
Proposition 3.3 & 621 P2 \\
Theorem 3.4 & 621 P3, P4 \\
Theorem 3.5 & 621 P6 \\
Corollary 3.6 & 621 P5 \\
the congruence (2.1): future-directed, ingoing & 619 P4 \\
the quadrupole perturbation solves the vacuum equations & 619 P1 \\
its amplitude: the far field is the excess quadrupole's Newtonian
potential & 619 P5 \\
Theorem 4.1 & 619 P2 (with 604 P2 for the Kerr part) \\
Corollary 4.2 & 619 P3 \\
§4 radial flatness (\(h_{rr} = 1 + 0\cdot c\)) and large-\(r\) series &
3016 P5, P6, C1 \\
Proposition 4.2a (universal \(O(Q/r^5)\) endomorphism
\(\mathbb M_{\rm closed}\)) & 3016 P7, C2 \\
Proposition 5.1 & 620 P1--P4 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  M. A. Abramowicz, G. J. E. Almergren, W. Kluźniak and A. V. Thampan,
  \emph{The Hartle--Thorne models of slowly rotating relativistic stars
  and the Kerr metric}, arXiv:gr-qc/0312070 (2003).
\item
  B. Carter, \emph{Global structure of the Kerr family of gravitational
  fields}, Phys. Rev.~174 (1968) 1559--1571.
\item
  C. Doran, \emph{A new form of the Kerr solution}, Phys. Rev.~D 61
  (2000) 067503.
\item
  J. B. Hartle, \emph{Slowly rotating relativistic stars. I. Equations
  of structure}, Astrophys. J. 150 (1967) 1005--1029.
\item
  J. B. Hartle and K. S. Thorne, \emph{Slowly rotating relativistic
  stars. II. Models for neutron stars and supermassive stars},
  Astrophys. J. 153 (1968) 807--834.
\item
  W. G. Laarakkers and E. Poisson, \emph{Quadrupole moments of rotating
  neutron stars}, Astrophys. J. 512 (1999) 282--287.
\item
  J. Natário, \emph{Painlevé--Gullstrand coordinates for the Kerr
  solution}, Gen.~Rel. Grav. 41 (2009) 2579--2586, arXiv:0805.0206.
\item
  G. Pappas and T. A. Apostolatos, \emph{Revising the multipole moments
  of numerical spacetimes and its consequences}, Phys. Rev.~Lett. 108
  (2012) 231104.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}R2{]} \emph{Clocks inside a star: the tilt of the Flamm embedding
  times the focusing of radial light}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322811}{10.5281/zenodo.24322811}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}